\documentclass[11pt,a4paper]{article}
\usepackage[inner=29mm,outer=29mm,top=26mm,bottom=27mm,headheight=23pt,headsep=12pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \begingroup
  \def\mapsize#1#2{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapsize{parenleft}{0028}\mapsize{parenright}{0029}
  \mapsize{bracketleft}{005B}\mapsize{bracketright}{005D}
  \mapsize{braceleft}{007B}\mapsize{braceright}{007D}
  \mapsize{radical}{221A}
  \pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{vextendsingle}{007C}
  \endgroup
\fi
\usepackage{tikz,xcolor,enumitem,fancyhdr,titlesec,needspace,caption}
\usepackage[unicode,bookmarksnumbered,colorlinks]{hyperref}
\definecolor{navy}{HTML}{152B42}
\definecolor{teal}{HTML}{006964}
\definecolor{muted}{HTML}{496275}
\definecolor{rust}{HTML}{AD491F}
\newcommand*{\AuthorName}{Etsuo Kato}
\newcommand*{\AuthorAffiliation}{}
\newcommand*{\AuthorEmail}{}
\hypersetup{pdftitle={Abel functions for exponential maps: Kneser's construction, sharp growth and analytic dependence},pdfauthor={\AuthorName},pdfsubject={Joint real analyticity, large-base derivative estimates and definability},linkcolor=teal,citecolor=teal,urlcolor=teal}
\newcommand{\papername}{Abel functions for exponential maps}
\renewcommand{\headrule}{\hbox to\headwidth{\color{teal!42}\leaders\hrule height .45pt\hfill}}
\titleformat{\section}{\Large\bfseries\color{navy}}{\color{teal}\thesection}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{teal}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt}{4pt}
\newtheoremstyle{paper}{7pt}{6pt}{\itshape}{}{\color{navy}\bfseries}{.}{.45em}{}
\theoremstyle{paper}
\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\U}{\mathbb H}
\newcommand{\Cs}{\mathbb C^\times}
\newcommand{\A}{\mathcal A_b}
\newcommand{\E}{\mathcal E}
\newcommand{\pr}{\pi_X}
\newcommand{\cl}{\operatorname{cl}_{\C}}
\newcommand{\conj}{\operatorname{conj}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\Arg}{\operatorname{Arg}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsf{doi:\,#1}}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prp}[1]{Proposition~\ref{#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}

\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=2em}
\renewcommand{\baselinestretch}{1.04}
\begin{document}
\pdfbookmark[0]{Abel functions for exponential maps}{title}
\thispagestyle{plain}
\noindent{\color{teal}\rule{\linewidth}{1.1pt}}\par
\noindent{\footnotesize\sffamily\color{muted}31 December 2026\quad\textperiodcentered\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\par
\vspace{7pt}
\noindent{\fontsize{22}{26}\selectfont\bfseries\color{navy}Abel functions for exponential maps\par}
\vspace{3pt}
\noindent{\fontsize{14}{18}\selectfont\color{teal}Kneser's construction, sharp growth and analytic dependence\par}
\ifx\AuthorName\empty\else
\vspace{6pt}\noindent\textbf{\AuthorName}\par
\ifx\AuthorAffiliation\empty\else
  \noindent{\small\AuthorAffiliation}\par
\fi
\ifx\AuthorEmail\empty\else
  \noindent{\small\href{mailto:\AuthorEmail}{\texttt{\AuthorEmail}}}\par
\fi
\fi
\vspace{11pt}
\begin{list}{}{\leftmargin=1.2em\rightmargin=1.2em}\item\relax\small
\textbf{Abstract.}
For $b>e^{1/e}$ we study holomorphic solutions of $A(b^z)=A(z)+1$ on the region bounded by a chord and its exponential image. Injectivity up to the open edges implies uniqueness modulo constants and coverage of the plane by integer translates. For locally univalent solutions the sharp criterion is $A''/A'=o(\delta^{-1-\kappa})$, where $\delta$ is the distance to the nearer end and $\kappa$ depends on the multiplier. We give a counterexample at the big-$O$ bound. A lift of the argument identifies the quotient construction with Kneser's periodic Riemann map.

The normalized Abel function and its real inverse are jointly real analytic in the base and the argument. We prove this by deforming the quotient sphere. For large $b$ the height derivative of tetration at one lies between positive constant multiples of $b\ln b\,\ln\ln b$ and $b\ln b\,(\ln\ln b)^3$. A uniform estimate for the Abel function yields parameter-free first-order definitions of real arithmetic on the positive reals from the ternary graph of tetration.
\end{list}
\section{Introduction}\label{sec:intro}
An Abel coordinate turns one step of iteration into translation by one. The equation alone leaves considerable freedom. If $A$ is a solution, so is $A+P(A)$ for every entire $1$-periodic function $P$. Which geometric or analytic conditions eliminate this freedom?

Kneser \cite{K} treated the real analytic iteration of the exponential in connection with its compositional square root. Trappmann and Kouznetsov \cite[Theorem 1 and Criterion 1]{TK} proved uniqueness on an initial region under injectivity, a normalization and coverage by integer translates. In \cite[Section 4, Theorem 5]{TK} they describe the Kneser construction for real bases above $e^{1/e}$ and state that it satisfies their criterion. This raises two questions. Does coverage follow for \emph{every} injective solution on this region? Why does the particular construction by a periodic Riemann map give that solution?

The surface obtained by gluing the two edges answers both questions. A normalized difference of logarithmic derivatives descends to the surface, where its growth controls removability at the two ends. A choice of logarithm in the Koenigs coordinate embeds half the surface in the plane. Comparing two disk coordinates then identifies the Abel functions.

How does this coordinate change with the base? For local parameter dependence we fix the chord and deform the arc. For estimates as $b\to\infty$ we instead fix the radius of the arc and use a disk across the glued edge. These two normalizations lead to Theorems~\ref{th:D} and~\ref{th:E}.

The application in \thm{th:F} asks how much arithmetic the graph encodes. For ordinary logarithms, $(\log_b x)(\log_c b)=\log_c x$ recovers multiplication by a change of base. The pair $A_b(x),A_c(b)$ need not determine $A_c(x)$, as shown in \sect{sec:arith}. Comparing two bases at a common height as both grow recovers multiplication in logarithmic coordinates. A further step identifies each number with its representative in those coordinates.

\Needspace{10\baselineskip}
\subsection{The initial region}
Put $\eta=e^{1/e}$ and fix $b>\eta$. Write $\U=\{z:\im z>0\}$, $\D=\{z:|z|<1\}$ and
\[
 \lambda=\ln b,\qquad f(z)=e^{\lambda z},\qquad g(z)=\Log z/\lambda ,
\]
where $\Log$ denotes the principal logarithm. Let $L=a+\ii v$ be the fixed point of $g$ in $\U$, and set $q=|L|$ and $\theta=\Arg L$. Indeed, $g(L)=L$ is equivalent to
\begin{equation}\label{eq:theta}
 \lambda L=\theta\cot\theta+\ii\theta,\qquad
 \lambda=\frac{\theta}{\sin\theta}\exp(-\theta\cot\theta),\qquad 0<\theta<\pi .
\end{equation}
The last expression for $\lambda$ increases from $1/e$ to infinity, with logarithmic derivative $((1-\theta\cot\theta)^2+\theta^2)/\theta$. Thus $L$ exists and is unique, $q=e^{\lambda a}$ and $\theta=\lambda v$. Write $L_-=a-\ii v$ for the conjugate fixed point and $\cl$ for closure in the finite plane.

We denote the initial region by $Q$ to distinguish it from the upper half-plane $\U$. In the notation of \cite[(10)--(11), Lemma 4]{TK}, it is the region bounded by a chord and its image,
\begin{equation}\label{eq:Q}
\begin{aligned}
 Q&=\{z:\re z\ge a,\ |z|\le q\}\setminus\{L,L_-\},\qquad \Omega=Q^\circ,\\
 \gamma&=\{a+\ii y:|y|<v\},\qquad \Gamma=f(\gamma)=\{qe^{\ii t}:|t|<\theta\}.
\end{aligned}
\end{equation}
We include both open edges. Since $\theta<\pi$, $f$ maps $\gamma$ bijectively onto $\Gamma$, whose real part is strictly greater than $a$. For $z\in Q$, $f(z)\in Q$ holds precisely on $\gamma$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\s/\a/\v/\q/\t/\b in {0/1.5/.31813/1.33724/1.37456/76.618/e,7.1/3/-.15567/.60725/.62688/104.378/e^3}{
\begin{scope}[shift={(\x,0)},scale=\s]
\fill[teal!9] (\a,\v) -- (\a,-\v) arc[start angle=-\t,end angle=\t,radius=\q] -- cycle;
\draw[->,muted!70] ({min(\a,0)-.85/\s},0)--({max(\q,1)+.62/\s},0);
\draw[->,muted!60] (0,{-\v-.26/\s})--(0,{\v+.47/\s});
\draw[teal,very thick] (\a,-\v)--(\a,\v);
\draw[rust,very thick] (\a,-\v) arc[start angle=-\t,end angle=\t,radius=\q];
\foreach \y/\label in {\v/L,-\v/L_-}{
 \node[circle,inner sep=0pt,minimum size=4.4pt,fill=white,draw=navy,thick] at (\a,\y) {};\node[anchor=east,inner sep=0pt] at ({\a-.128/\s},{\y+sign(\y)*.16/\s}) {$\label$};}
\node[circle,inner sep=0pt,minimum size=3.6pt,fill=navy] at (1,0) {};\node[below=2pt] at (1,0) {$1$};
\node[teal,left] at (\a,{.47*\v}) {$\gamma$};
\node[rust,right] at ({sqrt(\q*\q-.25*\v*\v)},{.5*\v}) {$\Gamma$};
\node[navy] at ({.42*\a+.58*\q},{.33*\v}) {$Q$};
\node[below] at ({.45*\q},{-\v-.26/\s}) {$b=\b$};
\end{scope}}
\end{tikzpicture}
\caption{The regions $Q$ at different scales, with the fixed points excluded. For $b>e^{\pi/2}$ the normalization point $1$ lies outside $Q$.}
\label{fig:Q}
\end{figure}

Let $\A$ consist of functions $A:Q\to\C$ holomorphic on $\Omega$, extending holomorphically through every point of both edges with the indicated values, and satisfying
\begin{equation}\label{eq:abel}
 A(f(z))=A(z)+1\qquad(z\in\gamma).
\end{equation}
By the identity theorem this is an identity of germs along $\gamma$. Throughout, injectivity on $Q$ includes both open edges. For later use put
\begin{equation}\label{eq:kappa}
 \delta(z)=\min(|z-L|,|z-L_-|),\quad m=f'(L)=\lambda L,\quad
 \mu=\Log m,\quad \kappa=\frac{2\pi\theta}{|\mu|^2}.
\end{equation}
Thus $|m|=\theta/\sin\theta>1$ and $\im\mu=\theta$. All endpoint estimates allow arbitrary approaches in $Q$.

\subsection{Main results}
\begin{main}[Uniqueness and automatic coverage]\label{th:A}
For every $d\in Q$ there is exactly one injective $A_0\in\A$ with $A_0(d)=0$. Every injective $A\in\A$ is $A_0+C$ for some $C\in\C$ and satisfies
\begin{equation}\label{eq:cover}
 A(Q)+\Z=\C,\qquad
 \lim_{z\to L}\im A(z)=+\infty,\qquad
 \lim_{z\to L_-}\im A(z)=-\infty .
\end{equation}
\end{main}
\Needspace{10\baselineskip}
\begin{main}[Sharp growth criterion]\label{th:B}
For $A\in\A$ the following conditions are equivalent, with $p_A=A''/A'$ wherever defined.
\begin{enumerate}
\item $A$ is injective on $Q$.
\item $A=A_0+C$ for some complex constant $C$.
\item $A'\ne0$ on $Q$ and $p_A=O(\delta^{-1})$ at both ends.
\item $A'\ne0$ on $Q$ and $p_A=o(\delta^{-1-\kappa})$ at both ends.
\end{enumerate}
Replacing $o$ by $O$ in \textup{(iv)} makes the implication to \textup{(i)} false.
\end{main}

To specify the construction in the next theorem, let $S=Q\cap\U$ and let $\chi$ be the Koenigs function of $g$ at $L$, normalized by $\chi'(L)=1$. Take a branch $\xi=(\log\chi)/\mu$ on $S$ and form
\begin{equation}\label{eq:K}
 W=\xi(S)+\Z,\qquad \rho:W\xrightarrow{\sim}\U,\qquad
 \rho(w+1)=\rho(w)+1,\qquad \Psi=\rho\circ\xi .
\end{equation}
The arrow denotes a biholomorphism. We call \eqref{eq:K} \emph{Kneser's construction}. It makes precise the prescription for general bases in \cite[pp.~73--74]{TK}. The next theorem establishes the existence of $\rho$.

\begin{main}[Identification]\label{th:C}
For every $b>\eta$, $W$ is a simply connected proper domain admitting a biholomorphism $\rho$ as in \eqref{eq:K}. For $d\in[a,q]$, every such $\Psi$ equals $A_0+C$ on $S$ with $C\in\R$. It extends through the real interval and both open edges, and its extension to $Q$ is injective and satisfies \eqref{eq:cover}.
\end{main}

\paragraph{From the fixed base to the real family.}
For $d\in[a,q]$, $A_0$ is real on $[a,q]$. Continue it along $\R$ by the Abel equation and then translate to obtain $A_b(1)=0$. This last normalization is imposed after continuation because $1$ need not lie in $Q$. Write $T_b=A_b^{-1}$ for the real inverse. Thus $A_b(0)=-1$, $T_b(0)=1$ and $T_b(1)=b$.

\clearpage
\subsection{Dependence on the base and arithmetic recovery}
We use primes for derivatives in the argument, with the base fixed. Thus $T_b'(1)$ measures variation in height at height one. The first result concerns dependence on both variables.
\begin{main}[Joint real analyticity]\label{th:D}
For the normalized Kneser family the maps
\[
 (b,x)\longmapsto A_b(x),\qquad (b,t)\longmapsto T_b(t)
\]
are jointly real analytic on $(\eta,\infty)\times\R$ and $(\eta,\infty)\times(-2,\infty)$, respectively. Their argument derivatives are strictly positive.
\end{main}

Write $R=|m|=\lambda q=\theta/\sin\theta$ and $k_b=A_b'(1)=A_b'(0)/\lambda$, with $\lambda=\ln b$. In the following estimates $F\lesssim G$ means $F\le C G$ for all sufficiently large $b$, with a constant $C>0$ independent of $b$.
\begin{main}[Large-base derivative estimates]\label{th:E}
As $b\to\infty$, $R\sim\ln\lambda$ and
\begin{equation}\label{eq:mainbounds}
 R^{-2}\lesssim qA_b'(0)\lesssim 1,\qquad
 b\lambda\ln\lambda\lesssim T_b'(1)\lesssim b\lambda(\ln\lambda)^3 .
\end{equation}
The two derivatives are related by the exact identity
\[
 T_b'(1)=\dfrac{b\lambda^2}{A_b'(0)}=\dfrac{b\lambda}{k_b}.
\]
Locally uniformly for $x>0$,
\begin{equation}\label{eq:mainprofile}
 A_b'(x)=\frac{k_b}{x}\bigl(1+O(R^{-1})\bigr),\qquad
 A_b(x)=k_b\ln x+O\bigl(k_b|\ln x|/R\bigr).
\end{equation}
In particular $k_b\to0$.
\end{main}

For fixed $x,y>1$ this gives $A_b(x)/A_b(y)\to\ln x/\ln y$. We use comparisons at two varying bases to express arithmetic in a language with only one relation.
\begin{main}[Parameter-free arithmetic]\label{th:F}
On the single underlying set $\R_{>0}$ take the ternary relation
\[
 \mathsf{Tet}(b,t,y)\quad\Longleftrightarrow\quad b>\eta\ \text{ and }\ T_b(t)=y .
\]
In the language of this relation and equality alone, $<$, addition, multiplication, the successor $t\mapsto t+1$, and $(x,y)\mapsto x^y$ are first-order definable without parameters on $\R_{>0}$.
\end{main}

\paragraph{Dependencies.}
Sections~\ref{sec:lift}--\ref{sec:surface} construct the quotient and its normalized coordinate. \sect{sec:id} identifies the Kneser solution. Sections~\ref{sec:seam}--\ref{sec:rigid} prove Theorems~\ref{th:A} and~\ref{th:B}, and \sect{sec:real} gives the real continuation. In \sect{sec:cont}, the proof of \thm{th:D} uses quasiconformal deformation. The estimate in \thm{th:E} uses only fixed-base univalence and distortion. The proof of \thm{th:F} in \sect{sec:arith} needs only continuity in the base and the leading profile. We give a separate normal-family proof of the required continuity.

\clearpage
\section{The logarithmic coordinate and its translates}\label{sec:lift}
\subsection{Linearization on the upper half-plane}
The map $g$ takes $\U$ biholomorphically onto $0<\im z<\pi/\lambda$ and fixes $L$ with derivative $1/m$. In disk coordinates centered at $L$, Schwarz's lemma bounds the modulus of $G(w)/w$ strictly below one on each closed concentric subdisk, where $G$ denotes the conjugate map. Thus $g^{\circ n}\to L$ locally uniformly.

Koenigs linearization \cite[Theorem 8.2]{M} gives a univalent $\chi_0$ near $L$, with $\chi_0(L)=0$, $\chi_0'(L)=1$ and $\chi_0\circ g=\chi_0/m$. Choose a smaller forward-invariant neighborhood for $g$. Given $z\in\U$, set $\chi(z)=m^n\chi_0(g^{\circ n}(z))$ once the orbit enters it. This is independent of $n$ and locally holomorphic. Using the same $n$ for two points proves injectivity by injectivity of $g$ and $\chi_0$. Since $\U$ is simply connected,
\begin{equation}\label{eq:chi}
 \chi(g(z))=\chi(z)/m,\qquad \chi(z)=(z-L)e^{B(z)},\qquad B(L)=0
\end{equation}
for a holomorphic $B$ on $\U$. Here the quotient $\chi(z)/(z-L)$ extends across $L$ with value one and has no zeros.

\subsection{The lifted argument}
For $z\in\U$ put
\begin{equation}\label{eq:divdiff}
 D_g(z)=\frac{g(z)-L}{z-L}=\frac{1}{\lambda}\int_0^1\frac{\dd t}{L+t(z-L)},
\end{equation}
using $g'(L)$ at $L$. The segment lies in $\U$, so the integral has negative imaginary part. Thus $-\pi<\Arg D_g(z)<0$. By \eqref{eq:chi} the exponential of the left side of
\begin{equation}\label{eq:exact}
 \Log D_g(z)+B(g(z))-B(z)=-\mu
\end{equation}
is $1/m$. The equality itself holds at $L$ since $\Log(1/m)=-\mu$, and hence everywhere by continuity. On $S$ use
\[
 \ell(z)=\Log(z-L)+B(z),\qquad \xi(z)=\ell(z)/\mu .
\]
This branch extends locally across both upper edges. It is univalent since $e^\ell=\chi$ is. Write $\gamma_+=\gamma\cap\U$ and $\Gamma_+=\Gamma\cap\U$.

\begin{lemma}[Overlap of integer translates]\label{lem:lift}
For $z,w\in S$ and $n\in\Z_{\ge0}$, the equality $\xi(w)=\xi(z)-n$ holds precisely in the following two cases.
\begin{enumerate}
\item $n=0$ and $w=z$,
\item $n=1$, $z\in\Gamma_+$ and $w=g(z)\in\gamma_+$.
\end{enumerate}
In particular, $\xi(f(w))=\xi(w)+1$ on $\gamma_+$.
\end{lemma}
\begin{proof}
Set $z_0=z$, $z_{j+1}=g(z_j)$, $\alpha_0=\Arg(z-L)$ and
\[
 \alpha_{j+1}=\alpha_j+\Arg D_g(z_j).
\]
No $z_j$ equals $L$ since $g$ is injective. Each $\alpha_j$ is an argument of $z_j-L$, and the sequence decreases strictly. Summation of \eqref{eq:exact} gives
\begin{equation}\label{eq:lift}
 \ln|z_n-L|+\ii\alpha_n+B(z_n)=\ell(z)-n\mu .
\end{equation}
This identity in $\C$ records full turns even when intermediate iterates leave $S$.

Suppose $\xi(w)=\xi(z)-n$. Exponentiation after multiplication by $\mu$ gives $\chi(w)=m^{-n}\chi(z)=\chi(z_n)$, whence $w=z_n$. Comparing \eqref{eq:lift} with $\ell(w)$ gives $\alpha_n=\Arg(w-L)\in[-\pi/2,\pi/2]$. But
\[
 \re(z_1-L)=\lambda^{-1}\ln(|z|/q)\le0,\qquad -3\pi/2<\alpha_1<\pi/2.
\]
Therefore $\alpha_1\le-\pi/2$, with equality precisely when $|z|=q$. This excludes $n\ge2$. In the equality case $z=qe^{\ii s}$ with $0<s<\theta$, so $w=a+\ii s/\lambda$ and $\alpha_1=\Arg(w-L)$. Equation~\eqref{eq:lift} then proves the converse. The case $n=0$ follows from injectivity.
\end{proof}

\begin{prop}[A slit half-plane description]\label{pr:slit}
Remove the downward segment from $L$ to the real boundary, writing
\[
 \Sigma=\U\setminus\{a+\ii y:0<y\le v\}.
\]
On $\Sigma$ let $\xi_\Sigma$ use $\arg(z-L)\in(-\pi/2,3\pi/2)$ in place of the principal argument in $\xi$. Then
\[
 W=\xi_\Sigma(\Sigma)+\Z .
\]
\end{prop}
\begin{proof}
On $S\setminus\gamma_+$ the branches agree. Points on $\gamma_+$ can be replaced by their images on $\Gamma_+$ using \lem{lem:lift}. This gives one inclusion. For $z\in\Sigma$ start the same lift at the specified argument. The steps tend to $-\theta$ by $z_j\to L$ and \eqref{eq:divdiff}. Let $j+1$ be the first index with $\alpha_{j+1}<-\pi/2$. Since each step is greater than $-\pi$, we have $-\pi/2\le\alpha_j<\pi/2$ and $-3\pi/2<\alpha_{j+1}<-\pi/2$. Thus $\re z_j\ge a$ and $\re z_{j+1}<a$, so $|z_j|<q$. Now $z_j\in S$ and \eqref{eq:lift} with the chosen initial argument gives $\xi_\Sigma(z)=\xi(z_j)+j$.
\end{proof}

Figure~\ref{fig:sheet} shows the corresponding translates in $W$. A single choice of sheet matters. If all logarithms over $\U\setminus\{L\}$ are admitted along with all integer translates, the resulting set is $\C$. Indeed, for any $w\in\C$, $e^{\mu(w-n)}$ tends to zero as $n\to\infty$ and hence lies in $\chi(\U)$ for all sufficiently large $n$. An unrestricted logarithm would admit $\mu(w-n)$ itself. By contrast, changing one continuous branch on $S$ only translates the entire construction by $2\pi\ii k/\mu$.

\section{The quotient and the canonical Abel function}\label{sec:surface}
\subsection{The two ends}
Glue the closed chord in $\cl(Q)$ to the closed circular arc by $z\sim f(z)$. Write $\pr:\cl(Q)\to X$ for the projection, $P_+=\pr(L)$, $P_-=\pr(L_-)$ and $X^*=X\setminus\{P_+,P_-\}$. Topologically $X$ is a sphere. To see this, collapse the top and bottom edges of a square separately to points. Map the remaining sides to $a+\ii y$ and $f(a+\ii y)$ with matching parameters, and extend the boundary homeomorphism across the disk. Identifying the sides now gives a cylinder capped at both ends by points. The upper half gives an open disk $X_+=\pr(S)\cup\{P_+\}$ with boundary $\pr([a,q])$.

At a glued pair use the identity on the chord side and the local inverse of $f$ on the arc side. Since $|f(z)|=e^{\lambda\re z}$, these charts fit along opposite sides of the chord. With the interior charts they give a complex structure on $X^*$. In particular, a holomorphic function on $Q$ with equal values at glued pairs descends holomorphically, by the identity theorem applied to its two germs.

Let $\E(w)=e^{2\pi\ii w}$. Set
\begin{equation}\label{eq:t}
 t(\pr(z))=\E(\xi(z))\quad(z\in S),\qquad t(P_+)=0 .
\end{equation}
By \lem{lem:lift}, $t$ is well defined, holomorphic away from $P_+$, and injective on $X_+$. As $z\to L$ in $S$,
\begin{equation}\label{eq:height}
 \im\xi(z)=-\frac{\theta}{|\mu|^2}\ln|z-L|+O(1),\qquad
 |t(\pr(z))|\asymp|z-L|^\kappa .
\end{equation}
Here $\asymp$ means the ratio stays between two positive constants. The bound follows from the bounded argument and $B(L)=0$. The continuous injection $t$ is open by invariance of domain, so $t$ gives a chart at $P_+$ compatible with the existing structure. Write $\conj(x+\ii y)=x-\ii y$ for complex conjugation, and let $J$ be the involution it induces on $X$. The chart $\sigma=\conj\circ t\circ J$ at $P_-$ completes $X$ to a compact Riemann surface with $J$ antiholomorphic.

\subsection{Normalization and the sign of the increment}
By genus-zero uniformization \cite[Corollary 16.13]{F}, there is a unique biholomorphism $u:X\to\widehat\C$ taking $P_+,P_-,\pr(d)$ to $0,\infty,1$, respectively. Write $U=u\circ\pr$. Then $U(Q)=\Cs$, and $U$ is locally biholomorphic even at the open edges by the seam charts. On the convex interior choose a logarithm of $U$ and adjust the local logarithms at the edges to agree with it. The local overlaps with the interior can be taken connected. We obtain
\begin{equation}\label{eq:A0}
 A_0=(2\pi\ii)^{-1}\log U,\qquad A_0(d)=0 .
\end{equation}

\begin{prop}[Canonical solution]\label{pr:canonical}
$A_0$ belongs to $\A$, is injective, has no critical points on $Q$ and satisfies \eqref{eq:cover}. At either end,
\[
 |A_0|=O(1+|\ln\delta|),\qquad |A_0'|\asymp\delta^{-1}.
\]
\end{prop}
\begin{proof}
The increment $A_0(f(z))-A_0(z)$ is integer-valued and continuous on $\gamma$. To compute it, write $U=t h(t)$ near the upper end, suppressing $\pr$, with $h$ holomorphic and $h(0)\ne0$. There
\begin{equation}\label{eq:local}
 A_0=\xi+\frac{\log h(t)}{2\pi\ii}+k,\qquad k\in\Z .
\end{equation}
The integer is constant on a sufficiently small connected corner. Indeed $Q$ near $L$ is the intersection of convex sets with the extreme point $L$ deleted. Take $z\in\gamma_+$ close enough that both points lie in this corner. The $h$ terms agree and \lem{lem:lift} gives increment $+1$. This proves \eqref{eq:abel} on the entire chord.

The only distinct points with equal $U$ values are glued pairs, where the increment separates them. For any $w\in\C$, solving $U(z)=\E(w)$ proves coverage. The limits follow from $\im A_0=-(2\pi)^{-1}\ln|U|$. Differentiation gives
\begin{equation}\label{eq:der}
 A_0'=\frac{\chi'}{\mu\chi}\left(1+t\,\frac{h'(t)}{h(t)}\right)
      =\frac{1+o(1)}{\mu(z-L)}.
\end{equation}
The estimate for $A_0$ follows from \eqref{eq:local}. At the other end use $1/U=\sigma\widetilde h(\sigma)$ with $\widetilde h(0)\ne0$ and the reflected coordinate. Nonvanishing everywhere follows from the local biholomorphicity of $U$.
\end{proof}

\begin{cor}\label{cor:general}
Every $A\in\A$ has a unique representation $A=A_0+\Phi(U)$ with $\Phi$ holomorphic on $\Cs$, and every such expression belongs to $\A$.
\end{cor}
\begin{proof}
The difference descends to $X^*$, which $u$ maps biholomorphically onto $\Cs$. The converse follows from invariance of $U$ along the seam.
\end{proof}

For the rest of the paper take $d\in[a,q]$ unless specified. The map $p\mapsto 1/\conj(u(Jp))$ has the same three normalizations as $u$, so the two maps coincide. The fixed locus of $J$ is precisely $\pr([a,q])$. Thus $u$ sends it onto the unit circle, and $u(X_+)=\D$ because $u(P_+)=0$. The symmetry of $U$ and the branch choice in \eqref{eq:A0} give
\[
 U(\conj z)=\frac{1}{\conj(U(z))},\qquad
 A_0(\conj z)=\conj(A_0(z)).
\]
Indeed, $A_0(\conj z)-\conj(A_0(z))$ is integer-valued and continuous on $Q$ and vanishes at $d$. Changing $d$ to any point of $Q$ merely subtracts the value there, as follows by rescaling $u$ and adjusting the logarithm.

\section{Identification with Kneser's construction}\label{sec:id}
\subsection{Uniformization of the periodic domain}
Put $V=t(X_+)=\{0\}\cup\E(\xi(S))$. By \sect{sec:surface}, $V$ is simply connected and $u\circ t^{-1}$ maps it biholomorphically onto $\D$. In particular $V\ne\C$ by Liouville's theorem. By periodicity,
\begin{equation}\label{eq:W}
 W=\E^{-1}(V\setminus\{0\}).
\end{equation}
Choose any Riemann map $r:V\to\D$ fixing zero. This choice requires only $V$. Since $r(\zeta)/\zeta$ extends without zeros across zero, it has a holomorphic logarithm $p$ on $V$. Define
\begin{equation}\label{eq:rho0}
 \rho_0(w)=w+\frac{p(\E(w))}{2\pi\ii}.
\end{equation}
It satisfies $\rho_0(w+1)=\rho_0(w)+1$ and $\E(\rho_0(w))=r(\E(w))$, so $\rho_0(W)\subset\U$.

If two images agree, injectivity of $r$ shows that the arguments differ by an integer, and the increment forces that integer to vanish. Given $y\in\U$, choose $w$ with $\E(w)=r^{-1}(\E(y))$. By \eqref{eq:W}, $w\in W$ and $\rho_0(w)-y$ is integral. Subtract this integer from $w$ to obtain a preimage. Thus $\rho_0$ is an open bijection onto $\U$, with holomorphic inverse. In particular $W$ is connected and simply connected. It is proper because a biholomorphism $\C\to\U$ would contradict Liouville's theorem.

\begin{proof}[Proof of \thm{th:C}]
For any other admissible $\rho$, $M=\rho\circ\rho_0^{-1}$ is an automorphism of $\U$ commuting with translation by one. Its M\"obius extension fixes $\infty$, the unique fixed point of that translation, so $M(y)=cy+s$ with $c>0$ and $s\in\R$. Commutation gives $c=1$.

The disk automorphism $r\circ t\circ u^{-1}$ fixes zero. Thus $r\circ t=e^{2\pi\ii\beta}u$ on $X_+$ for some $\beta\in\R$. Consequently
\[
 \E(\rho_0(\xi(z)))=r(t(\pr(z)))=\E(A_0(z)+\beta),\qquad z\in S .
\]
Connectedness makes $\rho_0\circ\xi-A_0-\beta$ a single integer $k$. Therefore $\Psi=A_0+\beta+k+s$ on $S$. The right side supplies the required continuation, including the values on $[a,q]$, and \prp{pr:canonical} supplies injectivity and coverage. We used neither a uniqueness criterion for Abel functions nor boundary regularity of $\chi$ on the real axis.
\end{proof}

\subsection{The real boundary and the choice of sheet}\label{sec:boundary}
For $b=e$ one has $\lambda=1$, $m=L$ and $\mu=\Log L$. In the unscaled coordinate $\log\chi$ the translation is by $\mu$. The domain of the final Riemann map in that coordinate is $\mu W$, and the map is $w\mapsto\rho(w/\mu)$. Thus \eqref{eq:K} implements the composition of the Koenigs function, its logarithm and a Riemann map described in \cite[Section 4]{TK} for Kneser's method \cite{K}. At regular points of the real interval, $\xi$ has boundary values from above. We call these values \emph{traces}. The next result describes the boundary using only these traces. We take both boundaries in the finite plane $\C$.

\begin{prop}[Boundary description]\label{pr:boundary}
Put $\mathcal P=\{f^{\circ j}(0):j\ge0\}$. For $x\in(a,q)\setminus\mathcal P$ the trace $\xi_+(x)=\lim_{S\ni z\to x}\xi(z)$ exists. Let $C_0$ be the set of these traces. Then
\begin{equation}\label{eq:closures}
 \partial V=\cl(\E(C_0)),\qquad
 \partial W=\cl(C_0+\Z).
\end{equation}
The domain $W$ is the component of $\C\setminus\cl(C_0+\Z)$ that contains $\{w:\im w>Y\}$ for all sufficiently large $Y$.
\end{prop}
\begin{proof}
For $x<0$ the upper branch of $g$ extends near $x$ with $g(x)\in\U$. For positive $x$ outside $\mathcal P$, successive real logarithms to base $b$ eventually reach a negative number. Indeed, $f(y)>y$ for all real $y$, using $(\ln y)/y\le1/e$ for $y>0$. An infinite decreasing positive orbit of $g$ would have a positive fixed limit or tend to zero. The latter is impossible since $g(y)<0$ below one. Precisely the points of $\mathcal P$ encounter zero. The increasing orbit of zero under $f$ tends to infinity, so $\mathcal P\cap[a,q]$ is finite.

For each allowed $x$, a finite iterate of the upper branches thus takes a neighborhood of $x$ into $\U$. The first image of a negative point has imaginary part $\pi/\lambda>v$. It cannot equal $L$. Equation~\eqref{eq:chi} therefore extends $\chi$ across $x$ with nonzero value and derivative. A local logarithm, adjusted to the branch on $S$, gives the asserted trace.

Write $F=t\circ u^{-1}:\D\to V$. Let $E_0$ be the image under $u\circ\pr$ of $\{a,q\}\cup(\mathcal P\cap[a,q])$. At every point of $\partial\D\setminus E_0$, the preceding extensions give a holomorphic continuation of $F$. The values there form $\E(C_0)$. They belong to $\partial V$ since an interior limit would contradict continuity of $F^{-1}$ in $V$. This gives $\cl(\E(C_0))\subseteq\partial V$.

Suppose a disk $N$ centered at $\zeta_0\in\partial V$ misses $\E(C_0)$. At every point of $N\cap\partial V$, all cluster values of $F^{-1}$ lie in $E_0$. Indeed, an interior cluster value would map to a point in $V$, and a boundary cluster value outside $E_0$ would give a trace image in $N$. On $N\cap V$ set
\[
 H_0(\zeta)=\prod_{e_0\in E_0}\big(F^{-1}(\zeta)-e_0\big).
\]
Extend $H_0$ by zero on $N\setminus V$. The cluster property and compactness of the closed disk imply continuity. By Rad\'o's theorem \cite[Theorem~12.14]{Rud}, $H_0$ is holomorphic on $N$ because it is holomorphic wherever it is nonzero. It is nonzero on $N\cap V$, so $\zeta_0$ is an isolated zero. A punctured disk about $\zeta_0$ therefore lies in $V$. The bounded function $F^{-1}$ would have a removable extension taking a value of modulus one at its center, contrary to the maximum modulus principle. Hence every neighborhood of every point of $\partial V$ meets $\E(C_0)$. This proves the first equality in \eqref{eq:closures}.

Since $\E$ is a local homeomorphism into $\Cs$ and omits zero, \eqref{eq:W} gives $\partial W=\E^{-1}(\partial V)$. To see explicitly how closure lifts, take $w\in\partial W$ and choose $c_n\in C_0$ with $\E(c_n)\to\E(w)$. Applying the local inverse at $\E(w)$ that takes $\E(w)$ to $w$ gives integers $k_n$ with $c_n+k_n\to w$. Conversely, every $c+k$ with $c\in C_0$ and $k\in\Z$ maps into $\partial V$, so the closed set $\partial W$ contains $\cl(C_0+\Z)$. This proves the second equality. Finally, $V$ contains a disk around zero, so $W$ contains a high upper half-plane. A connected open set is a component of the complement of its boundary.
\end{proof}

The closure in \eqref{eq:closures} is taken \emph{after} forming all translates. The integers $k_n$ in the proof may depend on $n$. The argument neither requires the translated traces to be closed nor prescribes a limit at a point of $\mathcal P$.

\prp{pr:slit} and \prp{pr:boundary} give two descriptions of the same choice of sheet. Neither assumes that the boundary is a Jordan curve. The historical comparison here concerns the specified periodic domain and normalization. It does not identify every possible analytic continuation of a multivalued logarithm.

\clearpage
\subsection{Horizontal sections in the logarithmic coordinate}\label{sec:fig}
The width of a high horizontal section can be read directly from the chart in \sect{sec:surface}. For $s>0$ small put $z_s=L-\ii s$. From the formula for $\ell$ in \sect{sec:lift},
\[
 \frac{\mathrm d}{\mathrm ds}\im\xi(z_s)
 =-\frac{\theta}{|\mu|^2s}+O(1).
\]
Thus for every sufficiently large $Y$ the chord has exactly one point near $L$ with $\im\xi=Y$. Write $w_Y$ for its image. The corresponding point on the arc has image $w_Y+1$ by \lem{lem:lift}.

Indeed, the entire circle $|\zeta|=e^{-2\pi Y}$ lies in $V$ for large $Y$, and its inverse under $t$ lies in an arbitrarily small neighborhood of $P_+$. This circle on the quotient meets the seam once, by the preceding monotonicity. Cutting there gives a single arc in $S$. Its image under $\xi$ lies on $\im w=Y$ and joins $w_Y$ to $w_Y+1$. Since $\xi$ is injective, that image is precisely the closed segment between the two points. The full level set under $t$ is this circle, so there are no other points of $\xi(S)$ at that height.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.65cm,y=3.65cm,font=\small,line join=round,line cap=round]
\def\chordpath{(-1.120387,-0.874764) -- (-1.137180,-0.814893) -- (-1.151102,-0.751393) -- (-1.162293,-0.686541) --
(-1.171445,-0.621838) -- (-1.179281,-0.558084) -- (-1.186356,-0.495634) -- (-1.193048,-0.434600) --
(-1.199596,-0.374976) -- (-1.206147,-0.316696) -- (-1.212787,-0.259672) -- (-1.219565,-0.203810) --
(-1.226505,-0.149012) -- (-1.233617,-0.095191) -- (-1.240904,-0.042263) -- (-1.248361,0.009850) --
(-1.255981,0.061215) -- (-1.263756,0.111896) -- (-1.271677,0.161950) -- (-1.279734,0.211427) --
(-1.287919,0.260375) -- (-1.296222,0.308834) -- (-1.304636,0.356844) -- (-1.313152,0.404438) --
(-1.321764,0.451649) -- (-1.330463,0.498504) -- (-1.339245,0.545031) -- (-1.348103,0.591252) --
(-1.357032,0.637190) -- (-1.366027,0.682865) -- (-1.375083,0.728294) -- (-1.384196,0.773496) --
(-1.393362,0.818486) -- (-1.402578,0.863278) -- (-1.411839,0.907885) -- (-1.421144,0.952320) --
(-1.430489,0.996594) -- (-1.439872,1.040717) -- (-1.449289,1.084700) -- (-1.458739,1.128551) --
(-1.468220,1.172280) -- (-1.477730,1.215893) -- (-1.487266,1.259398) -- (-1.496827,1.302802) --
(-1.506412,1.346111)}
\def\traceleft{(-1.120387,-0.874764) -- (-1.119409,-0.874458) -- (-1.116487,-0.873559) -- (-1.111661,-0.872126) --
(-1.104994,-0.870252) -- (-1.096570,-0.868059) -- (-1.086494,-0.865687) -- (-1.074886,-0.863286) --
(-1.061879,-0.861011) -- (-1.047618,-0.859012) -- (-1.032253,-0.857428) -- (-1.015941,-0.856383) --
(-0.998841,-0.855986) -- (-0.981111,-0.856323) -- (-0.962908,-0.857458) -- (-0.944383,-0.859438) --
(-0.925679,-0.862285) -- (-0.906933,-0.866004) -- (-0.888267,-0.870584) -- (-0.869795,-0.875996) --
(-0.851614,-0.882201) -- (-0.833812,-0.889148) -- (-0.816459,-0.896779) -- (-0.799616,-0.905033) --
(-0.783329,-0.913841) -- (-0.767632,-0.923138) -- (-0.752550,-0.932855) -- (-0.738097,-0.942928) --
(-0.724278,-0.953293) -- (-0.711093,-0.963891) -- (-0.698534,-0.974666) -- (-0.686589,-0.985568) --
(-0.675241,-0.996549) -- (-0.664470,-1.007568) -- (-0.654255,-1.018587) -- (-0.644571,-1.029572) --
(-0.635393,-1.040494) -- (-0.626697,-1.051327) -- (-0.618456,-1.062051) -- (-0.610646,-1.072645) --
(-0.603241,-1.083094) -- (-0.596216,-1.093386) -- (-0.589550,-1.103510) -- (-0.583219,-1.113457) --
(-0.577201,-1.123221) -- (-0.571477,-1.132797) -- (-0.566027,-1.142182) -- (-0.560833,-1.151374) --
(-0.555878,-1.160371) -- (-0.551146,-1.169174) -- (-0.546623,-1.177784) -- (-0.542293,-1.186202) --
(-0.538145,-1.194430) -- (-0.534167,-1.202471) -- (-0.530346,-1.210328) -- (-0.526673,-1.218004) --
(-0.523138,-1.225502) -- (-0.519732,-1.232827) -- (-0.516447,-1.239982) -- (-0.513275,-1.246971) --
(-0.510209,-1.253798) -- (-0.507243,-1.260468) -- (-0.504370,-1.266984) -- (-0.501584,-1.273351) --
(-0.498882,-1.279573) -- (-0.496257,-1.285653) -- (-0.493705,-1.291597) -- (-0.491223,-1.297406) --
(-0.488806,-1.303087) -- (-0.486450,-1.308641) -- (-0.484154,-1.314074) -- (-0.481912,-1.319388) --
(-0.479723,-1.324587) -- (-0.477584,-1.329674) -- (-0.475492,-1.334653) -- (-0.473445,-1.339527) --
(-0.471441,-1.344299) -- (-0.469478,-1.348972) -- (-0.467554,-1.353549) -- (-0.465667,-1.358032) --
(-0.463817,-1.362425) -- (-0.462000,-1.366729) -- (-0.460216,-1.370949) -- (-0.458463,-1.375085) --
(-0.456741,-1.379141)}
\def\traceright{(-0.120387,-0.874764) -- (-0.120778,-0.874888) -- (-0.121948,-0.875259) -- (-0.123888,-0.875884) --
(-0.126582,-0.876769) -- (-0.130009,-0.877924) -- (-0.134141,-0.879364) -- (-0.138946,-0.881100) --
(-0.144386,-0.883150) -- (-0.150420,-0.885527) -- (-0.157000,-0.888248) -- (-0.164078,-0.891326) --
(-0.171600,-0.894775) -- (-0.179511,-0.898604) -- (-0.187755,-0.902821) -- (-0.196275,-0.907431) --
(-0.205014,-0.912434) -- (-0.213915,-0.917829) -- (-0.222922,-0.923608) -- (-0.231982,-0.929762) --
(-0.241045,-0.936278) -- (-0.250062,-0.943137) -- (-0.258990,-0.950321) -- (-0.267788,-0.957807) --
(-0.276420,-0.965571) -- (-0.284854,-0.973586) -- (-0.293062,-0.981826) -- (-0.301021,-0.990262) --
(-0.308712,-0.998867) -- (-0.316119,-1.007612) -- (-0.323230,-1.016471) -- (-0.330038,-1.025417) --
(-0.336538,-1.034426) -- (-0.342727,-1.043472) -- (-0.348606,-1.052535) -- (-0.354178,-1.061593) --
(-0.359446,-1.070629) -- (-0.364418,-1.079624) -- (-0.369100,-1.088563) -- (-0.373501,-1.097433) --
(-0.377630,-1.106222) -- (-0.381497,-1.114919) -- (-0.385111,-1.123515) -- (-0.388483,-1.132003) --
(-0.391624,-1.140375) -- (-0.394543,-1.148626) -- (-0.397253,-1.156753) -- (-0.399762,-1.164751) --
(-0.402081,-1.172619) -- (-0.404219,-1.180353) -- (-0.406186,-1.187954) -- (-0.407991,-1.195419) --
(-0.409643,-1.202750) -- (-0.411150,-1.209947) -- (-0.412520,-1.217010) -- (-0.413761,-1.223940) --
(-0.414879,-1.230738) -- (-0.415883,-1.237407) -- (-0.416777,-1.243947) -- (-0.417570,-1.250360) --
(-0.418266,-1.256650) -- (-0.418871,-1.262817) -- (-0.419390,-1.268864) -- (-0.419829,-1.274793) --
(-0.420192,-1.280606) -- (-0.420483,-1.286306) -- (-0.420707,-1.291896) -- (-0.420867,-1.297377) --
(-0.420968,-1.302752) -- (-0.421013,-1.308023) -- (-0.421005,-1.313192) -- (-0.420948,-1.318263) --
(-0.420843,-1.323237) -- (-0.420695,-1.328116) -- (-0.420506,-1.332903) -- (-0.420278,-1.337599) --
(-0.420013,-1.342208) -- (-0.419715,-1.346731) -- (-0.419384,-1.351169) -- (-0.419023,-1.355527) --
(-0.418634,-1.359804) -- (-0.418218,-1.364003) -- (-0.417778,-1.368127) -- (-0.417314,-1.372176) --
(-0.416828,-1.376153)}
\def\chordrev{(-1.506412,1.346111) -- (-1.496827,1.302802) -- (-1.487266,1.259398) -- (-1.477730,1.215893) --
(-1.468220,1.172280) -- (-1.458739,1.128551) -- (-1.449289,1.084700) -- (-1.439872,1.040717) --
(-1.430489,0.996594) -- (-1.421144,0.952320) -- (-1.411839,0.907885) -- (-1.402578,0.863278) --
(-1.393362,0.818486) -- (-1.384196,0.773496) -- (-1.375083,0.728294) -- (-1.366027,0.682865) --
(-1.357032,0.637190) -- (-1.348103,0.591252) -- (-1.339245,0.545031) -- (-1.330463,0.498504) --
(-1.321764,0.451649) -- (-1.313152,0.404438) -- (-1.304636,0.356844) -- (-1.296222,0.308834) --
(-1.287919,0.260375) -- (-1.279734,0.211427) -- (-1.271677,0.161950) -- (-1.263756,0.111896) --
(-1.255981,0.061215) -- (-1.248361,0.009850) -- (-1.240904,-0.042263) -- (-1.233617,-0.095191) --
(-1.226505,-0.149012) -- (-1.219565,-0.203810) -- (-1.212787,-0.259672) -- (-1.206147,-0.316696) --
(-1.199596,-0.374976) -- (-1.193048,-0.434600) -- (-1.186356,-0.495634) -- (-1.179281,-0.558084) --
(-1.171445,-0.621838) -- (-1.162293,-0.686541) -- (-1.151102,-0.751393) -- (-1.137180,-0.814893) --
(-1.120387,-0.874764)}
\def\tracerev{(-0.416828,-1.376153) -- (-0.417314,-1.372176) -- (-0.417778,-1.368127) -- (-0.418218,-1.364003) --
(-0.418634,-1.359804) -- (-0.419023,-1.355527) -- (-0.419384,-1.351169) -- (-0.419715,-1.346731) --
(-0.420013,-1.342208) -- (-0.420278,-1.337599) -- (-0.420506,-1.332903) -- (-0.420695,-1.328116) --
(-0.420843,-1.323237) -- (-0.420948,-1.318263) -- (-0.421005,-1.313192) -- (-0.421013,-1.308023) --
(-0.420968,-1.302752) -- (-0.420867,-1.297377) -- (-0.420707,-1.291896) -- (-0.420483,-1.286306) --
(-0.420192,-1.280606) -- (-0.419829,-1.274793) -- (-0.419390,-1.268864) -- (-0.418871,-1.262817) --
(-0.418266,-1.256650) -- (-0.417570,-1.250360) -- (-0.416777,-1.243947) -- (-0.415883,-1.237407) --
(-0.414879,-1.230738) -- (-0.413761,-1.223940) -- (-0.412520,-1.217010) -- (-0.411150,-1.209947) --
(-0.409643,-1.202750) -- (-0.407991,-1.195419) -- (-0.406186,-1.187954) -- (-0.404219,-1.180353) --
(-0.402081,-1.172619) -- (-0.399762,-1.164751) -- (-0.397253,-1.156753) -- (-0.394543,-1.148626) --
(-0.391624,-1.140375) -- (-0.388483,-1.132003) -- (-0.385111,-1.123515) -- (-0.381497,-1.114919) --
(-0.377630,-1.106222) -- (-0.373501,-1.097433) -- (-0.369100,-1.088563) -- (-0.364418,-1.079624) --
(-0.359446,-1.070629) -- (-0.354178,-1.061593) -- (-0.348606,-1.052535) -- (-0.342727,-1.043472) --
(-0.336538,-1.034426) -- (-0.330038,-1.025417) -- (-0.323230,-1.016471) -- (-0.316119,-1.007612) --
(-0.308712,-0.998867) -- (-0.301021,-0.990262) -- (-0.293062,-0.981826) -- (-0.284854,-0.973586) --
(-0.276420,-0.965571) -- (-0.267788,-0.957807) -- (-0.258990,-0.950321) -- (-0.250062,-0.943137) --
(-0.241045,-0.936278) -- (-0.231982,-0.929762) -- (-0.222922,-0.923608) -- (-0.213915,-0.917829) --
(-0.205014,-0.912434) -- (-0.196275,-0.907431) -- (-0.187755,-0.902821) -- (-0.179511,-0.898604) --
(-0.171600,-0.894775) -- (-0.164078,-0.891326) -- (-0.157000,-0.888248) -- (-0.150420,-0.885527) --
(-0.144386,-0.883150) -- (-0.138946,-0.881100) -- (-0.134141,-0.879364) -- (-0.130009,-0.877924) --
(-0.126582,-0.876769) -- (-0.123888,-0.875884) -- (-0.121948,-0.875259) -- (-0.120778,-0.874888) --
(-0.120387,-0.874764)}
\def\xmark{-1.340191}
\def\rightchord{(-0.120387,-0.874764) -- (-0.137180,-0.814893) -- (-0.151102,-0.751393) -- (-0.162293,-0.686541) --
(-0.171445,-0.621838) -- (-0.179281,-0.558084) -- (-0.186356,-0.495634) -- (-0.193048,-0.434600) --
(-0.199596,-0.374976) -- (-0.206147,-0.316696) -- (-0.212787,-0.259672) -- (-0.219565,-0.203810) --
(-0.226505,-0.149012) -- (-0.233617,-0.095191) -- (-0.240904,-0.042263) -- (-0.248361,0.009850) --
(-0.255981,0.061215) -- (-0.263756,0.111896) -- (-0.271677,0.161950) -- (-0.279734,0.211427) --
(-0.287919,0.260375) -- (-0.296222,0.308834) -- (-0.304636,0.356844) -- (-0.313152,0.404438) --
(-0.321764,0.451649) -- (-0.330463,0.498504) -- (-0.339245,0.545031) -- (-0.348103,0.591252) --
(-0.357032,0.637190) -- (-0.366027,0.682865) -- (-0.375083,0.728294) -- (-0.384196,0.773496) --
(-0.393362,0.818486) -- (-0.402578,0.863278) -- (-0.411839,0.907885) -- (-0.421144,0.952320) --
(-0.430489,0.996594) -- (-0.439872,1.040717) -- (-0.449289,1.084700) -- (-0.458739,1.128551) --
(-0.468220,1.172280) -- (-0.477730,1.215893) -- (-0.487266,1.259398) -- (-0.496827,1.302802) --
(-0.506412,1.346111)}

\begin{scope}
\clip (-2.56,-1.28) rectangle (1.08,1.035);
\foreach \k in {-2,-1,0,1,2}{
 \begin{scope}[shift={(\k,0)}]
 \ifnum\k=0\def\myshade{teal!15}\else\def\myshade{teal!4}\fi
 \fill[\myshade] \chordrev -- \traceleft -- \tracerev -- \rightchord -- cycle;
 \end{scope}}
\foreach \k in {-1,0,1,2}{
 \begin{scope}[shift={(\k,0)}]
 \draw[muted!66,line width=.65pt,dashed] \chordpath;
 \end{scope}}
\foreach \k in {0,1}{
 \begin{scope}[shift={(\k,0)}]
 \draw[teal,line width=1.05pt] \chordpath;
 \end{scope}}
\foreach \k in {-2,-1,0,1,2}{
 \begin{scope}[shift={(\k,0)}]
 \draw[rust,line width=1.05pt] \traceleft;
 \draw[rust,line width=1.05pt] \traceright;
 \end{scope}}
\draw[muted!80,thin,densely dotted] (-2.56,.55)--(1.08,.55);
\draw[navy,very thick,->,>=stealth] (\xmark,.55)--({\xmark+1},.55);
\foreach \k in {0,1}{\fill[navy] ({\xmark+\k},.55) circle[radius=.017];}
\node[navy,above left=1pt] at (\xmark,.55) {$w_Y$};
\node[navy,above right=1pt] at ({\xmark+1},.55) {$w_Y+1$};
\node[navy,above] at ({\xmark+.5},.55) {$+1$};
\node[muted,anchor=west] at (-2.52,.68) {$\im w=Y$};
\node[teal] at (-.76,.0) {\large$\xi(S)$};
\node[navy] at (-1.76,.0) {$\xi(S)-1$};
\node[navy] at (.24,.0) {$\xi(S)+1$};
\node[navy,anchor=east] at (1.02,.86) {\large$W$};
\node[teal,anchor=east] at (-1.225,-.49) {$\xi(\gamma_+)$};
\node[teal,anchor=west] at (-.147,-.49) {$\xi(\Gamma_+)$};
\foreach \k/\c in {-1/{C_0-1},0/{C_0},1/{C_0+1}}{
 \node[rust] at ({-.84+\k},-1.092) {$\c$};}
\end{scope}
\draw[muted!50,thin] (-2.56,-1.28) rectangle (1.08,1.035);
\end{tikzpicture}
\caption{A numerical view of $W$ for $b=e$. The central region is $\xi(S)$. Its two solid side curves are identified after translation by one. The lower curves show portions of the real traces and their translates. The plot is cropped below, so it makes no assumption about limits at exceptional real points.}
\label{fig:sheet}
\end{figure}

For Figure~\ref{fig:sheet}, we used \eqref{eq:lift} with $n=70$, retaining the linear term $B(z_n)=-(z_n-L)/(2(L-1))+O(|z_n-L|^2)$ obtained from \eqref{eq:chi} at $b=e$. The indicated section has $Y=0.55$ and $w_Y\approx-1.34019+0.55\ii$. The accompanying Python script reproduces the plotted coordinates. The proof does not use these values.

\clearpage
\section{Uniform estimates at the two edges}\label{sec:seam}
\begin{lemma}\label{lem:nonzero}
If $A\in\A$ is injective on $Q$, then $A'$ has no zero on $Q$.
\end{lemma}
\begin{proof}
Only the edges need attention. If $A'(w)=0$ at $w\in\gamma$, in a local coordinate $s$ centered at $w$ we have $A=A(w)+s^k$, $k\ge2$. For $z\in\gamma$ near but distinct from $w$, let $s(z')=e^{2\pi\ii/k}s(z)$. Then $A(z')=A(z)$. If $\re z'\ge a$, both are in $Q$, a contradiction. Otherwise $f(z')\in\Omega$ since $|f(z')|<q$ and $\re f(w)>a$. The germ identity gives $A(f(z'))=A(f(z))$, again impossible. On $\Gamma$ use $A'(f(w))f'(w)=A'(w)$.
\end{proof}

\begin{lemma}[Seam estimate]\label{lem:seam}
For injective $A\in\A$,
\begin{equation}\label{eq:est}
 |p_A(z)|\le C/\delta(z)\qquad(z\in Q).
\end{equation}
The constant can be chosen uniformly for $b$ in any compact subinterval of $(\eta,\infty)$. On compact subarcs of the open edges, $p_A$ also extends with a uniform bound to neighborhoods of uniform size for nearby bases.
\end{lemma}
\begin{proof}
Write $p=p_A$ and $d_\Omega(z)=\dist(z,\partial\Omega)$. The normalized univalent function on the unit disk obtained from $A$ at $z$ on radius $d_\Omega(z)$ has second coefficient $d_\Omega(z)p(z)/2$. The second coefficient bound \cite{D} gives
\begin{equation}\label{eq:in}
 |p(z)|\le 4/d_\Omega(z)\qquad(z\in\Omega).
\end{equation}
We must replace the distance to the entire boundary by the distance to its two ends.

For $w=a+\ii y\in\gamma$ put $s=v-|y|$. Uniformly on the chord,
\[
 q-|w|=\frac{s(v+|y|)}{q+|w|}\asymp s,\qquad
 \re f(w)-a=q\big(\cos(\lambda|y|)-\cos\theta\big)\asymp s .
\]
The second ratio tends to $q\lambda\sin\theta>0$ at each end. For a fixed small $c>0$ the two margins $q-|z|$ and $\re f(z)-a$ remain at least a positive multiple of $s$ in $D(w,cs)$. On the right half use $p$ itself. On the left half $f$ takes values in $\Omega$, so use
\begin{equation}\label{eq:seam}
 \widetilde p(z)=p(f(z))f'(z)+\lambda .
\end{equation}
These formulas match as germs by differentiating \eqref{eq:abel} twice. They define a holomorphic function on the full disk. On the left, $q-|f(z)|\asymp a-\re z$. Thus \eqref{eq:in} on the two halves gives
\[
 |\widetilde p(z)|\le\frac{C}{|\re z-a|}\quad(\re z\ne a),\qquad
 \int_{D(w,cs)}|\widetilde p|^{1/2}\dd S\le Cs^{3/2},
\]
where $\dd S$ denotes area. The submean inequality for $|\widetilde p|^{1/2}$ on disks of radius $cs/2$ gives $\sup_{D(w,cs/2)}|\widetilde p|\le C/s$, including the center $w$.

Local inverses of $f$ send $D(f(w),c_1s)$ into $D(w,cs/2)$ for a sufficiently small fixed $c_1>0$. This follows from compactness of the closed chord and nonvanishing of $f'$. The part inside $\Omega$ maps to the left of the chord. Solving \eqref{eq:seam} for $p(f(z))$ gives the bound and extension at the arc, including $f(w)$ itself.

For a closest boundary point $w_*$ to $z\in\Omega$ we have $|\delta(w_*)-\delta(z)|\le d_\Omega(z)$. If $d_\Omega(z)<\varepsilon\delta(z)$ with small $\varepsilon$, $w_*$ is on an open edge. There $\delta(w_*)\asymp s$ for the corresponding chord parameter, also on the arc since $f$ is injective on the closed chord with nonvanishing derivative. Hence $z$ lies in one of the smaller disks just treated. Otherwise use \eqref{eq:in}. All comparisons persist on compact base intervals by \eqref{eq:theta}, compactness after rescaling $y$ by $v$, and the positive endpoint ratios. This proves both uniformity assertions.
\end{proof}

\begin{remark}
The only coefficient estimate in \eqref{eq:in} is $|a_2|\le2$ for a univalent $h(z)=z+a_2z^2+\cdots$ on $\D$. To recall the area argument, $k(z)=z\sqrt{h(z^2)/z^2}$, normalized by $k'(0)=1$, is odd and univalent: equality of two values forces the arguments to agree up to sign, and only zero maps to zero. The exterior map $G(w)=1/k(1/w)=w+\sum_{j\ge1}b_jw^{-j}$ has $b_1=-a_2/2$. For $r>1$ the positively oriented image of $|w|=r$ encloses area
\[
 \frac{1}{2\ii}\int_{|w|=r}\conj(G(w))G'(w)\dd w
 =\pi\left(r^2-\sum_{j\ge1}j|b_j|^2r^{-2j}\right).
\]
Its nonnegativity gives $|b_1|\le r^2$. Let $r\downarrow1$.
\end{remark}

\Needspace{8\baselineskip}
\section{Rigidity and the critical exponent}\label{sec:rigid}
\begin{proof}[Proof of \thm{th:A} and the equivalences in \thm{th:B}]
Existence follows from \prp{pr:canonical}. Lemmas~\ref{lem:nonzero} and~\ref{lem:seam} give (i)$\Rightarrow$(iii). Since $\kappa>0$, (iii) implies (iv). Also (ii) implies (i).

Assume (iv) and put
\begin{equation}\label{eq:comparison}
 H_A=\frac{p_A-p_{A_0}}{A_0'}.
\end{equation}
The denominator never vanishes. In the difference the additive term $\lambda$ in \eqref{eq:seam} cancels. Since $A_0'(f(z))f'(z)=A_0'(z)$, we obtain $H_A\circ f=H_A$ as germs along $\gamma$. Thus $H_A$ descends to a holomorphic function on $X^*$.

By \prp{pr:canonical} and \lem{lem:seam} applied to $A_0$, we have $H_A=o(\delta^{-\kappa})$. At the upper end \eqref{eq:height} gives $t H_A\to0$. The removable extension of this product vanishes at zero, so division by $t$ extends $H_A$ itself holomorphically. The lower end is identical with $\sigma$ in place of $t$. Compactness of $X$ now gives $H_A=c$.

Differentiating $(A'/A_0')e^{-cA_0}$ yields zero, so $A'=D_0e^{cA_0}A_0'$ with $D_0\ne0$. If $c\ne0$, integrate on $\Omega$ and continue to the edges to get $A=(D_0/c)e^{cA_0}+E_0$. On the chord this forces
\[
 1=(D_0/c)(e^c-1)e^{cA_0(z)}.
\]
If $e^c=1$ the right side vanishes, and otherwise it has nonzero derivative and cannot be constant on the chord. Hence $c=0$. The unit increment in \eqref{eq:abel} gives $D_0=1$, proving (ii). Now \eqref{eq:cover} holds for every injective solution, and prescribing the value at one point fixes the constant.
\end{proof}

\subsection{A simple pole at the threshold}
At the big-$O$ bound in \thm{th:B}(iv), $H_A$ can have a simple pole at either end. The following example realizes one of these poles.
\begin{example}\label{ex:sharp}
Let
\[
 \Phi(w)=\frac{1}{2\pi\ii}\sum_{n=1}^\infty\frac{w^n}{n\,n!},
 \qquad A=A_0+\Phi(U)-\Phi(1).
\]
Then $A(d)=0$ and $A\in\A$ by Corollary~\ref{cor:general}. Since $2\pi\ii w \Phi'(w)=e^w-1$ and $U'=2\pi\ii U A_0'$, we have
\[
 A'=A_0'e^U\ne0,\qquad p_A=p_{A_0}+U',\qquad H_A=2\pi\ii U .
\]
As $U(Q)=\Cs$, the difference $A-A_0$ is nonconstant, ruling out injectivity by \thm{th:A}. At the upper end $|U|\asymp\delta^\kappa$ and $|U'|=O(\delta^{\kappa-1})$. At the lower end $|U|\asymp\delta^{-\kappa}$, so $|U'|\asymp\delta^{-1-\kappa}$. The term $p_{A_0}=O(\delta^{-1})$ cannot cancel this leading growth. Thus $|p_A|\asymp\delta^{-1-\kappa}$ at the lower end. This proves sharpness in \thm{th:B}.
\end{example}

For comparison, taking the logarithmic derivative in \eqref{eq:der} gives
\[
 p_{A_0}(z)=-\frac{1}{z-L}+O(1)+O(\delta^{\kappa-1})\qquad(z\to L).
\]
The factor in parentheses there is holomorphic in $t$, equals one at zero and contributes $O(|t'|)$. The conjugate estimate holds at the lower end. For general $A=A_0+\Phi(U)$ one can also write $A=F\circ A_0$ with $F(w)=w+\Phi(\E(w))$. When $A'$ never vanishes, coverage by $A_0$ and periodicity of $F'$ give $F'\ne0$ on $\C$, and $H_A=(F''/F')\circ A_0$.

\section{Real symmetry and tetration}\label{sec:real}
\subsection{A one-sided criterion}
The following test uses the upper end alone. Its proof uses the quotient construction and does not invoke \thm{th:C}.
\begin{prop}\label{pr:sym}
Suppose $A\in\A$ is real on $[a,q]$ and $d\in[a,q]$. The following are equivalent.
\begin{enumerate}
\item $A=A_0+C$ with $C\in\R$,
\item $A$ is injective on $Q$,
\item $A$ is injective on $\Omega$,
\item $\im A$ is bounded below in $Q$ near $L$.
\end{enumerate}
\end{prop}
\begin{proof}
The first two implications are immediate. Under (iii), $A'$ is real and nonzero on $(a,q)$, hence positive by $A(q)-A(a)=1$. The identity theorem gives $A(\conj z)=\conj(A(z))$. A real value in $\Omega\cap\U$ would violate injectivity at a conjugate pair. By connectedness and the sign near $(a,q)$, $\im A>0$ throughout $\Omega\cap\U$. Continuity at the open edges gives (iv).

Under (iv), $\E(A)$ descends to $X^*$ and is bounded near $P_+$. It extends there. By Corollary~\ref{cor:general}, in the $u$ coordinate it equals $u\exp(2\pi\ii \Phi(u))$, of winding number one on each small positively oriented circle since the exponential factor has a single-valued logarithm. Thus the extension has a simple zero. Reflection gives a simple pole at $P_-$ by the identity
\[
 \E(A(\conj z))=\frac{1}{\conj(\E(A(z)))} .
\] The quotient by $u$ is holomorphic and nonzero on $X$, hence constant. Consequently $A-A_0$ is constant by connectedness, and real by evaluation at $d$.
\end{proof}

In Example~\ref{ex:sharp}, $A-A_0\to-\Phi(1)$ at the upper end. Even $\im A\to+\infty$ there cannot replace the symmetry hypothesis.

\subsection{Extending and inverting the real coordinate}\label{sec:extend}
Since $|U|=1$ on $[a,q]$, $A_0$ is real there. Its derivative is positive by nonvanishing and the unit increment. Since $f(x)>x$ for every real $x$, for $x<a$ iterate $f$ until reaching $[a,q]$ and subtract the number of steps from the terminal value of $A_0$. For $x>q$ use $g$ and add the number of steps. Both procedures terminate, as otherwise a bounded monotone sequence would give a real fixed point. They cannot skip the interval because $f(a)=q$. At a transition the two expressions agree as germs by \eqref{eq:abel} at $a$. Thus the continuation is real analytic with positive derivative and satisfies the Abel equation everywhere on $\R$.

Subtract its value at $1$ to obtain $A_b$. We also write $A_b$ on $Q$ for the correspondingly shifted solution. The order of normalization matters. By \eqref{eq:theta}, for $b>e^{\pi/2}$ we have $\theta>\pi/2$, $a<0$ and $q<1$ (Figure~\ref{fig:Q}). Since $A_b(0)=-1$ and $f(x)\to0$ as $x\to-\infty$, $A_b(x)\to-2$ there. The identity $A_b(f^{\circ n}(1))=n$ shows that
\begin{equation}\label{eq:T}
 A_b:\R\xrightarrow{\sim}(-2,\infty),\qquad
 T_b=A_b^{-1},\qquad T_b(0)=1,\qquad T_b(t+1)=b^{T_b(t)}.
\end{equation}
Strict increase and real analyticity alone do not give uniqueness. For $0<|\epsilon|<1/(2\pi)$, $A_b+\epsilon\sin(2\pi A_b)$ has both properties and the same normalization and increment.

\subsection{The inverse form of the construction}
Paulsen and Cowgill \cite{PC} study uniqueness on the tetration side. We record the inverse composition explicitly to relate the two conventions. Normalize $\rho$ by a real translation so that $\rho\circ\xi=A_b$ on $S$. The local inverse of $\chi$ at zero extends to an entire function $P$ by
\[
 P(s)=f^{\circ n}\big(\chi_0^{-1}(s/m^n)\big)\qquad(n\ \text{sufficiently large}).
\]
Successive choices agree by local linearization. This gives $P(ms)=f(P(s))$ and $P(\chi(z))=z$ on $\U$ by the identity theorem. Thus $K(w)=P(e^{\mu w})$ continues the inverse of $\xi$ and satisfies $K(w+1)=f(K(w))$. On $\U$ in the height variable the formula is
\begin{equation}\label{eq:inv}
 T_b(y)=K(\rho^{-1}(y)).
\end{equation}
Writing $\kappa_b$ for tetration, with $\psi_b$ for the uncorrected Abel coordinate and $\rho_b$ for the map to the half-plane, we obtain $\kappa_b=\psi_b^{-1}\circ\rho_b^{-1}$. If the correction is instead taken from the half-plane to the periodic domain, it is already $\rho^{-1}$, as in the inverse-coordinate convention of \cite[Section 2]{P}.

To justify \eqref{eq:inv}, the right side is holomorphic on $\U$ and takes $A_b(z)$ to $z$ for $z\in S$. Near any interior point of $(a,q)$ the real derivative of $A_b$ is positive, so its local inverse agrees with this formula on an open upper half-neighborhood. The real inverse has a holomorphic germ at every real height above $-2$. Continuing along that interval by overlapping disks gives agreement on each upper half-disk by the identity theorem. Reflection then gives a holomorphic continuation to $\C\setminus(-\infty,-2]$. We make no assertion of global injectivity of this continued inverse.

\section{Dependence on the base}\label{sec:cont}
\subsection{Continuity by normal families}
For arithmetic recovery we need the intermediate value property of $b\mapsto A_b(\eta)$ on a tail of the base interval. We first establish continuity independently of the parameter theorem used for \thm{th:D}.
\begin{prop}\label{pr:cont}
If $b_n\to b>\eta$, then $A_{b_n}$ converges to $A_b$ locally uniformly along the real axis, including the derivatives of each fixed order.
\end{prop}
\begin{proof}
Use subscripts $n$ for the moving data. By \eqref{eq:theta} the edges and endpoints vary continuously. Fix $d\in(a,q)$, discard finitely many indices and set
\[
 F_n(z)=\frac{A_{b_n}(z)-A_{b_n}(d)}{A_{b_n}'(d)},\qquad
 c_n=1/A_{b_n}'(d)>0.
\]
Then $F_n(d)=0$, $F_n'(d)=1$, and the increment is $c_n$. Since $p_{F_n}=p_{A_{b_n}}$, \lem{lem:seam} bounds these logarithmic derivatives uniformly on every compact subset of $\Omega$ for large $n$. On a compact convex hull containing $d$ and lying inside $\Omega$, integrate $p_{F_n}$ along segments from $d$ to bound $|F_n'|$ above and away from zero. A second integration bounds $F_n$. Apply Montel's theorem on an increasing exhaustion of $\Omega$ by relatively compact convex domains containing $d$. Each such domain lies in $\Omega_n$ for all sufficiently large $n$. A diagonal subsequence converges locally uniformly to $F$ on $\Omega$, with $F'(d)=1$. Hurwitz's theorem \cite[Theorem~2.12]{Bel} gives univalence of the nonconstant limit on each domain of the exhaustion, hence on $\Omega$.

We detail the continuation of this convergence to the edges. At any fixed point of either open edge, the last assertion of \lem{lem:seam} gives a fixed disk on which $p_{F_n}$ extends with a common bound for large $n$. Choose a point $z_*$ of that disk in $\Omega$. On a slightly smaller disk containing $z_*$ the formula
\[
 F_n'(z_*)\exp\left(\int_{z_*}^z p_{F_n}(\zeta)\dd\zeta\right)
\]
extends the derivative. Its primitive with value $F_n(z_*)$ extends $F_n$, since the disk intersects $\Omega_n$ in a convex set. These extensions are locally bounded, and every subsequential limit agrees with $F$ on the interior overlap. Normality and uniqueness thus give convergence on the disk along the same subsequence. This also gives convergence at moving points of the edges.

In particular $c_n=F_n(q_n)-F_n(a_n)\to c=F(q)-F(a)$. This limit is positive since $F$ is real on the interval and $F'$ is positive on its interior by univalence and normalization. Passing to the limit at $a_n+\ii y$ and its image for every $|y|<v$ gives $F/c\in\A$. By \prp{pr:sym},
\[
 F/c=A_b-A_b(d)
\]
on $Q$. Thus $A_{b_n}-A_{b_n}(d)$ has this same limit on the initial region for every converging subsequence obtained above.

For a real $x$ choose a finite forward or inverse iterate taking it into $[a,q]$ for the limiting base. Use that same iterate on a neighborhood of $x$ for all large $n$. The terminal point is in a disk of convergence, including when it lands exactly on an edge. The increment identity continues to hold on these disks as germs, and the extensions there agree on real points with the real continuations by real analyticity. The same finite expression therefore gives local holomorphic convergence at $x$. Applying it also at $1$ removes the unknown additive constant. Every subsequence admits this extraction with the same normalized limit. A finite cover of a compact real interval and Cauchy's formula give the assertion.
\end{proof}

In particular, if $(b_n,x_n)\to(b,x)$ and $I$ is a compact interval containing $x$ and all sufficiently late $x_n$, then
\[
 |A_{b_n}(x_n)-A_b(x)|\le
 \sup_{y\in I}|A_{b_n}(y)-A_b(y)|+|A_b(x_n)-A_b(x)|\longrightarrow0.
\]

\Needspace{12\baselineskip}
\subsection{Deforming the quotient sphere}\label{sec:deform}
We now work directly with the surface of \sect{sec:surface}. The parameters $b$ and $\theta$ are locally real-analytic functions of each other by \eqref{eq:theta}. Fix $\theta_0\in(0,\pi)$. In the coordinate $\zeta=(z-a)/v$ the closed chord is $C=[-\ii,\ii]$ for every $\theta$. The closed arc is $\Gamma_\theta=G_\theta(C)$, where
\begin{equation}\label{eq:edgefamily}
 G_\theta(\zeta)=\frac{f(a+v\zeta)-a}{v}
 =\frac{\exp(\theta\zeta)-\cos\theta}{\sin\theta}.
\end{equation}
Let $D_\theta$ denote the interior of the rescaled region and $X_\theta$ its quotient sphere, including the two ends. In this subsection the subscript $0$ on these data denotes the reference parameter $\theta_0$. The real seam point has representatives $0$ and $G_\theta(0)$ in the scaled coordinates.

\begin{lemma}[An edge-compatible deformation]\label{lem:deform}
For real $\theta$ near $\theta_0$ there are bi-Lipschitz maps $\Lambda_\theta:\overline D_0\to\overline D_\theta$ with $\Lambda_{\theta_0}=\id$, depending real analytically on $\theta$ in $W^{1,\infty}(D_0)$. They descend to quasiconformal maps $\widehat\Lambda_\theta:X_0\to X_\theta$ that are the identity in corresponding chord charts near the open seam. One can also arrange that $\Lambda_\theta$ is the identity on a fixed neighborhood of any one prescribed point in $D_0$.
\end{lemma}
\begin{proof}
Because $\theta_0<\pi$, the branch of $G_0^{-1}$ taking $\Gamma_0$ to $C$ extends holomorphically to a neighborhood of the closed arc. There set $M_\theta=G_\theta\circ G_0^{-1}$. This map fixes both ends $E=\{-\ii,\ii\}$ even for complex $\theta$ close to $\theta_0$.

Choose a cutoff $\psi$ supported in this neighborhood, equal to one near the open arc and zero near the open chord. We can keep it zero near the chosen interior point. To control its gradient use a smooth cutoff of
\[
 \frac{\dist(\zeta,C)}{\dist(\zeta,C)+\dist(\zeta,\Gamma_0)}
\]
that is zero near $0$ and one near $1$, then localize near the arc. Since the edges meet transversely, the denominator is comparable to $\dist(\zeta,E)$ near the ends. Hence $|\nabla\psi|\le C_1/\dist(\zeta,E)$ almost everywhere. Put
\begin{equation}\label{eq:deform}
 \Lambda_\theta=\id+\psi(M_\theta-\id)
\end{equation}
and extend the perturbation by zero off the neighborhood and at the ends.

The parameter series for $M_\theta-\id$ converges in $C^1$ on a smaller closed neighborhood containing the support, and every coefficient vanishes at $E$. If $h$ is such a coefficient, then $|h(\zeta)|\le C_2\|h\|_{C^1}\dist(\zeta,E)$ near $E$. The product rule therefore bounds $\|\psi h\|_{W^{1,\infty}}$ by a constant times $\|h\|_{C^1}$. This proves convergence in the claimed norm.

For real $\theta$ sufficiently close to $\theta_0$, the perturbation has Lipschitz constant less than one by convexity of $D_0$. Thus $\Lambda_\theta$ is bi-Lipschitz onto its image. Its boundary values and the Jordan curve theorem identify this image with $\overline D_\theta$. In the chord chart it is the identity on both sides, since $G_\theta^{-1}\circ\Lambda_\theta\circ G_0=\id$ on the arc side. Consequently it descends to a quasiconformal homeomorphism off the two ends. These isolated points are removable. Indeed, in local coordinates the distortion inequality bounds the Dirichlet integral on a punctured disk by a constant times the area of the bounded image. The weak derivatives extend across the center by integration by parts on shrinking circles, and the distortion inequality still holds almost everywhere.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Joint real analyticity}\label{sec:analytic}
\begin{proof}[Proof of \thm{th:D}]
Normalize the uniformizing coordinate $u_\theta:X_\theta\to\widehat\C$ at the two ends and the real seam point, with values $0,\infty,1$ respectively. This is the choice $d=a$ in \sect{sec:surface}. The map
\[
 w_\theta=u_\theta\circ\widehat\Lambda_\theta\circ u_0^{-1},
 \qquad u_0=u_{\theta_0},
\]
fixes $0,1,\infty$. Let $\varphi$ be the fixed chart taking the uniformized reference sphere off its seam and ends back to $D_0$. The Beltrami coefficient of $w_\theta$ is almost everywhere
\begin{equation}\label{eq:beltrami}
 \nu_\theta=
 \left(\frac{\partial_{\bar\zeta}\Lambda_\theta}
            {\partial_\zeta\Lambda_\theta}\circ\varphi\right)
 \frac{\overline{\varphi'}}{\varphi'} .
\end{equation}
The seam is a real-analytic arc away from its endpoints and has area zero. By \lem{lem:deform}, the denominator stays close to one in $L^\infty$. Pullback by the fixed chart and multiplication by the unimodular factor preserve the norm. Thus $\theta\mapsto\nu_\theta$ is real analytic in $L^\infty(\C)$.

Since $\nu_{\theta_0}=0$, it extends holomorphically to a small complex parameter disk with norm uniformly below one. By the Ahlfors--Bers parameter theorem \cite[Theorem~11]{AB}, the normalized solutions depend holomorphically on the parameter, locally uniformly in the space variable. For real parameters the solutions equal $w_\theta$ by uniqueness. On a fixed open set where the coefficient vanishes for all nearby real parameters, it vanishes for the complex extension as well, by the identity theorem in $L^\infty$ on that set. The solutions there are holomorphic in space, so Cauchy's formula gives joint holomorphy and the same conclusion for space derivatives.

Write $U_\theta$ for the local expression of $u_\theta$ in scaled coordinates. Near a chosen real interior point use the last assertion of \lem{lem:deform}. There $U_\theta=w_\theta\circ U_{\theta_0}$, and the same formula holds in the chord chart at the real seam. Hence $U_\theta$ varies jointly analytically on these charts. The additive normalization of the Abel function disappears on differentiation. By \eqref{eq:A0},
\begin{equation}\label{eq:localvariation}
 A_b'(a+v\zeta)=\frac{1}{2\pi\ii v}\frac{U_\theta'(\zeta)}{U_\theta(\zeta)} .
\end{equation}
Here $a,v$ depend real analytically on the base and the denominator is nonzero. The chord chart extends this formula across the seam using the unit increment.

For any given base and real $x$, choose a finite composition $F_b$ of forward or inverse iterates as in \sect{sec:extend}, taking one more inverse step if the terminal value is $q$. For nearby $(b,x)$ the same expression is analytic and lands in the interior chart or the extended chord chart. Differentiating the Abel identity gives
\[
 A_b'(x)=A_b'(F_b(x))F_b'(x).
\]
Thus $A_b'(x)$ is jointly real analytic everywhere. Integrate from $1$ to $x$ to recover $A_b(x)$. A finite cover of the fixed integration segment gives a common complex parameter neighborhood, and the last piece has a local holomorphic primitive in the endpoint. Finally $A_b'(x)>0$ by \sect{sec:extend}. Apply the real analytic inverse function theorem to $(b,x)\mapsto(b,A_b(x))$ and use \eqref{eq:T} to obtain the assertion for $T_b$.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Derivative estimates for large bases}\label{sec:large}
The previous deformation is local in the parameter. For $b\to\infty$ we change scale so that the circular arc has radius one. The main point is to bound the normalized derivative from below by using the unit increment across the seam.

\begin{proof}[Proof of \thm{th:E}]
As $b\to\infty$, \eqref{eq:theta} gives $\theta\to\pi$, $R=\theta/\sin\theta\to\infty$ and $c=-\cos\theta\to1$. Since $a=-cq$,
\begin{equation}\label{eq:largeparam}
 q=e^{-cR}=\frac{R}{\lambda}\longrightarrow0,\qquad
 \ln\lambda=\ln R+cR\sim R .
\end{equation}
In the coordinate $z=q\zeta$ the interior of the initial region and the gluing map become
\[
 \Omega_b^*=\{\re\zeta>-c,\ |\zeta|<1\},\qquad
 F(\zeta)=f(q\zeta)/q=\exp(R(\zeta+c)).
\]
Put $\mathcal A(\zeta)=A_b(q\zeta)-A_b(0)$ and $B_*=\mathcal A'(0)=qA_b'(0)$. We have $\mathcal A(0)=0$ and $\mathcal A(1)-\mathcal A(-c)=1$.

\smallskip
\noindent\emph{Upper bound.}
The disk $|\zeta|<c$ lies in $\Omega_b^*$ for all large bases. Since $0<qc/2<1$, monotonicity and $A_b(1)-A_b(0)=1$ give $0<\mathcal A(c/2)<1$. Apply the growth theorem to the normalized univalent function $\mathcal A(cz)/(cB_*)$ at $z=1/2$. This gives $2cB_*/9\le\mathcal A(c/2)<1$ and hence $B_*\lesssim1$. We use the classical growth and distortion theorems throughout \cite[Chapter~2]{D}.

\smallskip
\noindent\emph{A chart across the chord.}
Put $\varepsilon=1/(4R)$ and $D_*=\{|\zeta+c|<2\varepsilon\}$. Its open right half lies in $\Omega_b^*$, since for large $R$
\[
 |\zeta|^2\le c^2+4\varepsilon^2<1,\qquad 1-c^2=\theta^2/R^2 .
\]
The map $F$ takes its open left half injectively into $\Omega_b^*$ with modulus less than one and argument of absolute value less than $1/2$. This image has positive real part, whereas the right half of $D_*$ has negative real part. The two images in the interior are disjoint and neither meets the glued edge. Together with the one-to-one identification of the diameter with part of the seam, this gives an injective chart in the quotient. In particular
\[
 \widetilde{\mathcal A}(\zeta)=
 \begin{cases}
 \mathcal A(\zeta),&\re\zeta\ge-c,\\
 \mathcal A(F(\zeta))-1,&\re\zeta<-c
 \end{cases}
\]
is holomorphic and univalent on $D_*$. Indeed, the germs agree by \eqref{eq:abel} and $\E(\widetilde{\mathcal A})$ is a nonzero constant times the uniformizing coordinate on this chart.

\smallskip
\noindent\emph{Lower bound.}
Let $p_\pm=-c\pm\varepsilon$ and $y=F(p_-)=e^{-1/4}$. Both $p_+$ and $y$ lie in $|\zeta|<c$ for large $R$. Growth and distortion there give
\[
 |\mathcal A(y)|\lesssim B_*,\qquad
 |\mathcal A(p_+)|\lesssim B_*\varepsilon^{-2},\qquad
 |\mathcal A'(p_+)|\lesssim B_*\varepsilon^{-3}.
\]
On $[p_-,p_+]$ distortion on $D_*$ compares $|\widetilde{\mathcal A}'|$ to $|\mathcal A'(p_+)|$ by an absolute factor, since the segment lies in the closed half-radius disk. Integrating yields
\[
 |\widetilde{\mathcal A}(p_-)-\mathcal A(p_+)|
 \lesssim \varepsilon|\mathcal A'(p_+)|\lesssim B_*\varepsilon^{-2}.
\]
As $\widetilde{\mathcal A}(p_-)=\mathcal A(y)-1$, the triangle inequality gives $1\lesssim B_*\varepsilon^{-2}$. This proves $R^{-2}\lesssim B_*$.

\smallskip
\noindent\emph{The inverse derivative.}
Differentiate $A_b(f(x))=A_b(x)+1$ at $x=0,1$. Since $T_b(1)=b$,
\begin{equation}\label{eq:inverseheight}
 A_b'(0)=\lambda A_b'(1)=b\lambda^2 A_b'(b),\qquad
 T_b'(1)=\frac{1}{A_b'(b)}=\frac{b\lambda R}{B_*}.
\end{equation}
The bounds on $B_*$ and \eqref{eq:largeparam} give \eqref{eq:mainbounds}.

\smallskip
\noindent\emph{The profile on compact intervals.}
Fix a compact interval in $(0,\infty)$ and enlarge it to contain $1$. For $x$ there put $s=(\ln x)/\lambda$, so $s/q=(\ln x)/R=O(R^{-1})$ uniformly. The distortion theorem on $|\zeta|<c$, applied on the real diameter where the derivatives are positive, gives
\[
 \frac{1-r}{(1+r)^3}\le \frac{A_b'(s)}{A_b'(0)}
 \le\frac{1+r}{(1-r)^3},\qquad r=\frac{|s|}{cq}=O(R^{-1}).
\]
Now $A_b'(x)=A_b'(s)/(\lambda x)$ by the Abel identity. This proves the first estimate in \eqref{eq:mainprofile}. Integration from $1$ to $x$ proves the second, including at $x=1$. Finally $k_b=B_*/R$, so $R^{-3}\lesssim k_b\lesssim R^{-1}$.
\end{proof}

In particular, locally uniformly for $x>1$,
\begin{equation}\label{eq:asym}
 A_b(x)=k_b\ln x\,(1+O(R^{-1})),\qquad k_b\longrightarrow0 .
\end{equation}
Only this last estimate and \prp{pr:cont} are needed for the comparisons of bases below.
\Needspace{14\baselineskip}

\section{Application to arithmetic recovery}\label{sec:arith}
We prove \thm{th:F}. All variables range over $\R_{>0}$. The base, height and output belong to the same sort. The symbols $T_b(t)$ and $A_b(y)$ abbreviate unique values read from $\mathsf{Tet}(b,t,y)$, the latter only for $y>1$. No function outside its indicated range is used in a defining formula. In particular, height zero is unavailable.

\subsection{Order and the meaning of limits}
Let $\mathcal B$ and $U_1$ be the first and third projections of $\mathsf{Tet}$. Externally these are $(\eta,\infty)$ and $(1,\infty)$ by \eqref{eq:T}. The element $1$ is the unique $t$ with $\mathsf{Tet}(b,t,b)$ for every $b\in\mathcal B$. For $b,c\in\mathcal B$ define
\[
 b<_{\mathcal B}c\ \Longleftrightarrow\ A_b(c)\in U_1 .
\]
This is the usual order there since $A_b(b)=1$. On all of $\R_{>0}$ use
\[
 x<y\ \Longleftrightarrow\
 \exists b\in\mathcal B\ \big(T_b(x),T_b(y)\in\mathcal B
 \ \text{ and }\ T_b(x)<_{\mathcal B}T_b(y)\big).
\]
Indeed $A_b(\eta)\to0$ by \eqref{eq:asym}, so for every pair of positive heights a common large base makes both outputs eligible. Strict increase proves the equivalence. Now $\eta$ is definable as the greatest lower bound of $\mathcal B$.

Every limit below abbreviates a first-order neighborhood condition. For instance, for a definable relation $\mathsf{M}_y$ on bases, the value $w$ of a two-base limit of $P_x(b,c)$ is specified by
\begin{equation}\label{eq:limit}
\begin{aligned}
 \forall l,h\in\R_{>0}\ \big(l<w<h\ \Longrightarrow\
 &\exists m_0\in\mathcal B\ \forall b,c\in\mathcal B\\
 &((b,c>m_0\ \land \mathsf{M}_y(b,c))\Longrightarrow l<P_x(b,c)<h)\big).
\end{aligned}
\end{equation}
Here $b,c>m_0$ abbreviates two comparisons. The one-variable versions at infinity and at a right endpoint use $s>m_0$ and $1<h<h_0$, respectively. We verify that the limiting ranges are cofinal or approach the endpoint, so these tests are not vacuous.

\subsection{Multiplication and addition in logarithmic coordinates}
For $x,y\in U_1$ put
\begin{equation}\label{eq:times}
 \mathsf{M}_y(b,c)\ \Longleftrightarrow\ A_b(\eta)=A_c(y),\qquad
 x\otimes y=\lim_{\substack{b,c\to\infty\\ \mathsf{M}_y(b,c)}} T_c(A_b(x)).
\end{equation}
For any lower bound choose $b_0$ above it, then $c$ above it with $0<A_c(y)<A_{b_0}(\eta)$. By \prp{pr:cont} and \eqref{eq:asym} the intermediate value theorem gives $b>b_0$ satisfying $\mathsf{M}_y(b,c)$.

For the external verification only, write $\phi(x)=\log_\eta x=e\ln x$. Let $w_*=\phi^{-1}(\phi(x)\phi(y))$. Given $1<l<w_*<h$, \eqref{eq:asym} implies for all sufficiently large $b,c$
\[
 \frac{A_c(l)}{A_c(y)}<
 \frac{A_b(x)}{A_b(\eta)}<
 \frac{A_c(h)}{A_c(y)}.
\]
Indeed the limiting ratios are $\ln l/\ln y$, $\ln x/\ln\eta$ and $\ln h/\ln y$. Under $\mathsf{M}_y$ the denominators agree, so strict increase gives the required squeeze. This proves \eqref{eq:limit} even for lower bounds at or below one. Thus $\otimes$ represents multiplication via $\phi$ and has unit $\eta$. Define $x\oslash y$ by $(x\oslash y)\otimes y=x$.

Fix temporarily $d_*\in\mathcal B$ and put $F_*=T_{d_*}|_{U_1}$, with range $(d_*,\infty)$. Define
\begin{equation}\label{eq:plus}
 x\oplus y=\lim_{h\downarrow1}
 F_*^{-1}\!\left(\big(F_*(h\otimes x)\otimes F_*(h\otimes y)\big)\oslash d_*\right)\oslash h .
\end{equation}
The inverse is evaluated above $d_*$ since both factors exceed $d_*$. To check the formula, let $F=\phi\circ F_*\circ\phi^{-1}$, $u=\phi(x)$, $v=\phi(y)$ and $\epsilon=\phi(h)$. The right extension at zero has $F(0)=C_*=\phi(d_*)>0$ and $F'(0)=T_{d_*}'(1)/d_*>0$. Then
\[
 \frac{F(\epsilon u)F(\epsilon v)}{C_*}
 =C_*+\epsilon F'(0)(u+v)+O(\epsilon^2).
\]
Applying $F^{-1}$ and dividing by $\epsilon$ yields $u+v+O(\epsilon)$. Hence $\phi(x\oplus y)=u+v$, independently of $d_*$. We have constructed a copy $M=(U_1,\oplus,\otimes,<)$ of positive real arithmetic. The external isomorphism $\phi$ has not been used in a definition.

\subsection{Defining the logarithm in the arithmetic copy}
In this subsection we display operations of $M$ in ordinary numerical notation through $\phi$. In particular $1$ now denotes $1_M=\eta$. The graph of $G=F^{-1}$ is available as the graph of $F_*^{-1}$ read in $M$. For $r>1$ define in $M$
\begin{equation}\label{eq:Ln}
 \ln_M(r)=\lim_{s\to\infty}
 \frac{G(rs)-G(s)}{s\big(G(s+1)-G(s)\big)} .
\end{equation}
Both differences are positive for large $s$ and are expressed by inverse addition. We show that this limit is $\ln r$.

For the verification set $A=A_{d_*}$, $\ell_*(x)=\ln x/\ln d_*$ and $k=1/(e\ln d_*)$. For large $s$, the Abel equation gives
\[
 G(s)=e\ln A(\exp(s/e))=e\ln(1+A(ks)).
\]
Writing $p=A''/A'$, differentiation gives
\[
 A'(x)=\frac{A'(\ell_*(x))}{x\ln d_*},\qquad
 p(x)=\frac{p(\ell_*(x))}{x\ln d_*}-\frac1x .
\]
Choose $X$ so large that $\ell_*(x)<x/2$ and $1/(x\ln d_*)\le1/2$ for $x\ge X$. Iterating to $[\ell_*(X),X]$ bounds both functions by geometric series. Substitution then gives $A'(x),p(x)=O(1/x)$. Uniformly for $u$ in compact subsets of $(0,\infty)$, $\ell_*(ux)-\ell_*(x)=\ell_*(u)$ is bounded. Integrating $p$ and $A'$ between these two logarithmic arguments yields
\[
 \frac{A'(ux)}{A'(x)}
 =\frac1u\,\frac{A'(\ell_*(ux))}{A'(\ell_*(x))}\longrightarrow\frac1u,
 \qquad A(ux)-A(x)\longrightarrow0 .
\]
Consequently $G'(us)/G'(s)\to1/u$ locally uniformly. Divide both numerator and denominator of \eqref{eq:Ln} by $sG'(s)$. The first tends to $\int_1^r\dd u/u=\ln r$, and the second tends to one by the mean value theorem. This proves the claim. Inverting $\ln_M$ gives $\exp_M$ on positive arguments and, in particular, $e_M=\exp_M(1_M)$.

\Needspace{19\baselineskip}
\subsection{Returning to the original underlying set}
We now distinguish elements of $\R_{>0}$ from their representatives in $M$. For $x\in U_1$ define
\[
 \iota_>(x)=\exp_M(x\oslash e_M).
\]
Externally $\phi(\iota_>(x))=\exp(\phi(x)/e)=x$. For $b,y\in U_1$, define $P_>(b,y)$ as the unique $v\in U_1$ such that
\[
 \iota_>(v)=\exp_M\big(\iota_>(y)\otimes\ln_M(\iota_>(b))\big).
\]
The right side is greater than $1_M$ and so lies in the range of $\iota_>$. This recovers $b^y$ when both inputs exceed one. That restricted operation suffices. For any $t\in\R_{>0}$ and $b\in\mathcal B$ put
\[
 S_1(t)=A_b\big(P_>(b,T_b(t))\big).
\]
Both arguments of $P_>$ exceed one. By \eqref{eq:T} the displayed expression equals $t+1$ independently of $b$. We can now define $\iota:\R_{>0}\to U_1$ by
\[
 \iota(t)\oplus\eta=\iota_>(S_1(t)).
\]
It satisfies $\phi(\iota(t))=t$ and is a bijection. For example, $x+y=z$ is defined by $\iota(x)\oplus \iota(y)=\iota(z)$, and the same formula with $\otimes$ defines multiplication. For $x>1$ and arbitrary $y>0$, use $\iota(x^y)=\exp_M(\iota(y)\otimes\ln_M(\iota(x)))$. For $x=1$ return one, and for $x<1$ use the reciprocal of the power of $1/x$.

Every temporary base can be existentially quantified because each resulting operation is independent of that choice. All function notation expands into graphs of unique values and all limits into order formulas of the form \eqref{eq:limit}. This completes the proof of \thm{th:F}.\hfill$\square$

\subsection{Why the full graph matters}
The two scalar observations $A_b(x)$ and $A_c(b)$ do not by themselves determine $A_c(x)$. Take $b=c^c$ and $x=b^b$. Both observations equal $2$, but $x=c^{c^{c+1}}$, so $A_c(x)=2+A_c(c+1)$. For $c=3/2$ this is greater than $4$ since $c+1>c^c$, whereas for $c=2$ it is smaller than $4$. Both bases are admissible. Formula~\eqref{eq:times} instead compares entire changes of height at a common landmark.

\Needspace{10\baselineskip}
\section{Scope and related work}\label{sec:scope}
Trappmann and Kouznetsov \cite{TK} allow more general initial regions. For \eqref{eq:Q}, \thm{th:A} derives coverage from univalence. Theorem~\ref{th:C} specifies the sheet in their Theorem~5 and proves injectivity and coverage. The sharp exponent in \thm{th:B} depends on the multiplier and the chosen edges.

Translation quotients also appear in Fatou coordinates \cite[Theorems~10.8--10.9]{M} and cylinder renormalization \cite[Section~7]{Y}. Here both fixed points repel and $f(\Omega)$ misses $Q$. We glue the edges and fill the ends. Theorem~\ref{th:D} leaves open analyticity at $b=\eta$, where the fixed points merge. Theorem~\ref{th:E} leaves open the precise asymptotics of $qA_b'(0)$. Theorem~\ref{th:F} uses several bases and a common domain for heights and values.

Two applications use these results. Theorems~\ref{th:D} and~\ref{th:E} give the hypotheses of the growth criterion that excludes exceptional pairs \cite[Theorems~4--5]{Pairs}. Theorem~\ref{th:C} identifies the phase law in \cite[\S7]{Bayes}, where Theorems~\ref{th:D} and~\ref{th:E} give regularity and a conditional limit.

\clearpage
\appendix
\section{A second rigidity argument}\label{sec:appendix}
For an alternative proof of \thm{th:B}(iii)$\Rightarrow$(ii), put $z=L+r e^{\ii(s-\pi/2)}$. The conditions $\re z\ge a$ and $|z|\le q$ give $0\le s\le\pi$ and $\sin(\theta-s)\ge r/(2q)$. For small $r$ this leaves $0\le s\le\theta-\arcsin(r/(2q))$, including $s=\theta/2$.

From a fixed small radius follow the ray $s=\theta/2$, then the arc of radius $r$. Since $|\dd\ln|A'||\le |p_A|\,|\dd z|$, the variation of $\ln|A'|$ is $O(1+|\ln r|)$. Thus $|A'|$ grows at most as a power of $1/r$. Integration along the same path gives $|A|=O(r^{-N})$ for some integer $N$. Reflect the path for the lower end.

By Corollary~\ref{cor:general}, $A=A_0+\Phi(U)$. Since $A_0=O(1+|\ln r|)$ and $|U|\asymp r^\kappa$ above, $|U|^{-1}\asymp r^\kappa$ below, $\Phi$ has at most poles at zero and infinity. Hence $\Phi(w)=\sum_{j=-m_0}^{n_0}c_j w^j$ and
\[
 A'/A_0'=P(U),\qquad P(w)=1+2\pi\ii\sum_{j=-m_0}^{n_0}j c_j w^j .
\]
Since $U(Q)=\Cs$ and neither derivative vanishes even on the seam, $P$ has no zero in $\Cs$. Such a Laurent polynomial is a monomial, and its constant coefficient is one. Thus $P=1$ and $\Phi$ is constant.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{AI use disclosure.} OpenAI ChatGPT (GPT-6.3 Astra) formulated the main theorems and developed their proofs. It wrote and revised the manuscript and helped with the literature search, typesetting and numerical illustrations. Anthropic Claude Opus 5.5 reviewed successive drafts for gaps, suggested corrections and checked whether Figure 2 could be reproduced. The numerical reproduction uses Python with mpmath.
\end{minipage}\par

\phantomsection
\end{document}